\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage{url}
\usepackage[usenames,dvipsnames]{color}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Bombieri--Lang and Waring's problem over number fields]{Bombieri--Lang, Hypothesis $K^*$, and Waring's problem over number fields}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{davidson@math.kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\date{}

\begin{abstract}
In a companion paper we showed that the weak Bombieri--Lang conjecture over $\mathbb{Q}$ implies Hypothesis $K^*$ in Waring's problem. Here we extend the method to a number field $K$. Under the same hypothesis, the equation $x_1^k+\dots+x_k^k=y_1^k+\dots+y_k^k$ has $O(X^{k+2/d})$ solutions with the $x_i$ and $y_i$ in a box containing about $X$ integers of $K$, for every integer $d\geqslant 2$. In the exponent $k+2/d$, the term $k$ is best possible, because the diagonal solutions, in which $x_i=y_i$ for every $i$, already number about $X^k$; the term $2/d$ is the loss incurred by an auxiliary substitution of degree $d$. The Waring number $G_K(k)$ for eligible targets in $K$ then lies between the largest ordinary local width and the larger of $2k+1$ and the largest primitive local width. Almost all eligible targets need at most the larger of $k+1$ and the largest ordinary local width. Exact computations of dyadic widths give, for instance, the values $G_{\mathbb{Q}(\sqrt2)}(8)=17$ and $G_{\mathbb{Q}(\sqrt[7]{2})}(16)=69$ under the conjecture. Unconditionally, for each power of two $k\geqslant 8$ we exhibit a number field in which congruences alone force at least $4k+3$ summands, and at least $4k+11$ when $k\geqslant 256$.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

Let $G(k)$ denote the least number $s$ such that every sufficiently large positive integer is the sum of at most $s$ positive integral $k$-th powers. Write $e(z)=\exp(2\pi iz)$, and put
\[
M_k(P)=\int_0^1\Bigl|\sum_{1\leqslant x\leqslant P}e(\alpha x^k)\Bigr|^{2k}\,\mathrm{d}\alpha .
\]
This is the number of solutions of $x_1^k+\dots+x_k^k=y_1^k+\dots+y_k^k$ in integers $x_i$ and $y_i$ between $1$ and $P$. In \cite{DW2026BL} we showed that the weak form of the conjecture of Bombieri and Lang \cite{Lan1986} implies the bound
\begin{equation}\label{rational}
M_k(P)\ll_{k,d}P^{k+2/d}
\end{equation}
for all integers $k\geqslant 3$ and $d\geqslant 2$; see \cite[Theorem~1.2]{DW2026BL}. Let $r_{k,k}(m)$ be the number of representations of $m$ as a sum of $k$ positive integral $k$-th powers. Since $d$ is arbitrary, the bound \eqref{rational} gives Hypothesis $K^*$ (see \cite{Hoo1997}), namely
\[
\sum_{m\leqslant N}r_{k,k}(m)^2\ll_{k,\varepsilon}N^{1+\varepsilon}\qquad(\varepsilon>0).
\]
It follows that $G(k)\leqslant 2k+1$ when $k\geqslant 3$ is not a power of two, and that $G(k)=4k$ when $k\geqslant 4$ is a power of two \cite[Corollary~1.3]{DW2026BL}. In particular, one has $G(8)=32$ under the conjecture.

In this paper we extend these results to number fields. The moment estimate carries over with the same exponent. The local problem is richer, however, and the conditional answers in Waring's problem move in both directions when the ground field is extended. The hypothesis throughout is the following.

\begin{conjecture}[Weak Bombieri--Lang over $\mathbb{Q}$]\label{conj:BL}
If $V/\mathbb{Q}$ is a smooth projective geometrically integral variety of positive dimension with big canonical bundle, then $V(\mathbb{Q})$ is contained in a proper Zariski closed subset of $V$.
\end{conjecture}

Alp\"oge has recently announced that he and a collaborator have proved Vojta's conjecture \cite{Voj1987} and, among other results, a qualitative form of the Bombieri--Lang conjecture \cite{Alp2026}. Lean statements of these results have been released, but the proofs have not yet appeared. The qualitative statement allows number fields both for the variety and for its points, and taking both fields to be $\mathbb{Q}$ gives Conjecture~\ref{conj:BL}.\footnote{The statement is in the file \texttt{BombieriLangConjecture.lean} of the archive \cite{Alp2026}, which ends with the declaration \texttt{theorem statement :\ Statement}. One clause of the proposition \texttt{Statement} asserts the following. Let $V$ be a projective variety of general type and of positive dimension over a number field $k$. Then, for every number field $F\supseteq k$, the set $V(F)$ lies on a hypersurface that does not contain $V$. This is statement~(a) of the entry for the file in \cite{Desc2026}. In the file, general type is defined through valuations of the function field. A variety $V$ as in Conjecture~\ref{conj:BL} satisfies that definition: take the algebraically independent ratios of the sections defining a generically finite pluricanonical map of $V$, and note that these sections are regular at the centre of every divisorial valuation, by properness and smoothness.} If the announced proof is confirmed, then all of the conditional results of this paper hold unconditionally.

\subsection{The critical moment}\label{ss:nf}
Let $K$ be a number field of degree $n=[K:\mathbb{Q}]$, with ring of integers $\mathcal{O}$, and put $V=K\otimes_{\mathbb{Q}}\mathbb{R}$. The letter $K$ in the name of Hypothesis $K^*$ is traditional, and has nothing to do with the field $K$. For $x\in V$ write $\|x\|_\infty=\max_{v\mid\infty}|x|_v$, using the ordinary absolute value at the complex places, and put
\[
\mathcal{B}(P)=\{x\in\mathcal{O}:\|x\|_\infty\leqslant P\}\quad\text{and}\quad X=P^n .
\]
Then $\#\mathcal{B}(P)\asymp_KX$ for $P\geqslant 1$.

\begin{theorem}\label{nf:th:moment}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $K$ be a number field, let $k\geqslant 3$ and $d\geqslant 2$ be integers, and let $a_1,\dots,a_{2k}\in K^\times$. Then
\[
\#\Bigl\{z\in\mathcal{B}(P)^{2k}:\ \sum_{i=1}^{2k}a_iz_i^k=h\Bigr\}\ll_{K,a,k,d}X^{k+2/d}
\]
uniformly for $h\in K$ and $P\geqslant 1$.
\end{theorem}

When $K=\mathbb{Q}$, the choice $h=0$ with the coefficients $+1$ and $-1$ each taken $k$ times recovers \eqref{rational}. Over a general field the same choice bounds the number of pairs of representations of a common target as a sum of $k$ $k$-th powers with roots in $\mathcal{B}(P)$. This is the analogue of Hypothesis $K^*$, and in terms of $X$ its exponent $k+\varepsilon$ is the same as over $\mathbb{Q}$. The restriction on the roots matters at complex places, where large summands can cancel, and because units give infinitely many targets of bounded norm.

\subsection{Waring's problem}\label{ss:waring}
Put $J_k(\mathcal{O})=\sum_{x\in\mathcal{O}}\mathbb{Z}x^k$. A target $\nu$ is \emph{eligible} if it belongs to $J_k(\mathcal{O})$ and is positive at every real embedding of $K$. Following Birch \cite{Bir1961} and the first author's work on the Waring--Siegel problem \cite{Dav1999,Dav2026}, let $G_K(k)$ be the least $s$ for which each eligible $\nu$ of sufficiently large absolute norm is a sum of at most $s$ $k$-th powers of totally positive integral roots $x_i$, with $|\mathrm{N}x_i|\ll_{K,k,s}|\mathrm{N}\nu|^{1/k}$. Over $\mathbb{Q}$ this recovers $G(k)$. At a finite place $v$, write $A_v$ for the ring of integers of $K_v$, and let $J_k(A_v)$ be the closed additive group generated by the $k$-th powers in $A_v$. Its \emph{ordinary width} $w_k(A_v)$ is the least number of $k$-th powers in $A_v$ sufficient to represent every element of $J_k(A_v)$. Its \emph{primitive width} $\Gamma_{0,A_v}(k)$ is defined in the same way, except that every representation must contain at least one unit root, including those of the target zero. Put
\[
W_K(k)=\sup_{v\nmid\infty}w_k(A_v)\quad\text{and}\quad \Gamma_{0,K}(k)=\sup_{v\nmid\infty}\Gamma_{0,A_v}(k).
\]
Representing the target minus one and appending $1^k$ shows that
\[
W_K(k)\leqslant\Gamma_{0,K}(k)\leqslant W_K(k)+1.
\]

\begin{theorem}\label{nf:th:main}
Assume weak Bombieri--Lang over $\mathbb{Q}$. For every number field $K$ and every integer $k\geqslant 3$ one has
\begin{equation}\label{nf:eq:main}
W_K(k)\leqslant G_K(k)\leqslant\max\{2k+1,\Gamma_{0,K}(k)\}.
\end{equation}
More precisely, put $s=\max\{2k+1,\Gamma_{0,K}(k)\}$. Then every eligible $\nu$ of sufficiently large norm is a sum of $s$ $k$-th powers of totally positive integers $x_i$ of $K$ that satisfy $|x_i|_v\ll_{K,k}|\nu|_v^{1/k}$ at each infinite place $v$. Moreover, let $A_K(k)$ be the least number of summands for which the targets representable by at most that many such powers have relative density one among the eligible targets in every balanced region of \S\ref{nf:sec:density}. Then
\begin{equation}\label{nf:eq:density-main}
W_K(k)\leqslant A_K(k)\leqslant\max\{k+1,W_K(k)\}.
\end{equation}
\end{theorem}

The lower bounds in \eqref{nf:eq:main} and \eqref{nf:eq:density-main} are unconditional, and the implied constants and the threshold for the norm of the target may depend on $K$. When $K=\mathbb{Q}$ one has $G_{\mathbb{Q}}(k)=G(k)$, and $\Gamma_{0,\mathbb{Q}}(k)$ is the number $\Gamma_0(k)$ of \cite[\S8]{VW2002}. So \eqref{nf:eq:main} contains the classical deduction of the bounds for $G(k)$ from Hypothesis $K^*$; see \cite[(17.3)]{VW2002}. When the ordinary and primitive widths agree at a value at least $2k+1$, the two bounds in \eqref{nf:eq:main} coincide.

\begin{table}[htbp]
\centering
\caption{Eighth powers in four fields. The upper bound $35$ is from \cite{Dav2026}, and the upper bounds $33$ are from \cite[Theorem~1.2 and Appendix~F]{DW2026}. The lower bounds come from congruences at $2$.}
\label{tab:intro-octic}
\begin{tabular}{@{}lcc@{}}
\toprule
Field $K$ & Unconditional information & Under weak Bombieri--Lang\\
\midrule
$\mathbb{Q}$ & $G_K(8)\in\{32,33\}$ & $G_K(8)=32$\\
$\mathbb{Q}(\sqrt2)$ & $17\leqslant G_K(8)\leqslant 33$ & $G_K(8)=17$\\
$\mathbb{Q}(\sqrt[3]{2})$ & $G_K(8)=35$ & $G_K(8)=35$\\
$\mathbb{Q}(\sqrt[5]{2})$ & $21\leqslant G_K(8)\leqslant 33$ & $G_K(8)=21$\\
\bottomrule
\end{tabular}
\end{table}

Eighth powers illustrate how far the answer can move in either direction on extending the ground field. The unconditional statements in this paragraph, and in the middle column of Table~\ref{tab:intro-octic}, are quoted from the first author's work on the Waring--Siegel problem \cite{Dav2026} and from its joint revision \cite{DW2026}. The conditional statements that depend on them are deduced in \S\ref{sec:fieldconseq}. One has $G_K(8)\leqslant 35$ for every $K$, with equality over $\mathbb{Q}(\sqrt[3]{2})$ \cite{Dav2026}. Moreover, one has $G_K(8)=35$ whenever some dyadic completion of $K$ is isomorphic to $\mathbb{Q}_2(\sqrt[3]{2})$, and $G_K(8)\leqslant 33$ for every other field \cite[Theorem~1.2 and Appendix~F]{DW2026}. Thus the value $34$ does not occur. Under weak Bombieri--Lang the second alternative can be sharpened. If $K$ has a dyadic completion isomorphic to $\mathbb{Q}_2$ and none isomorphic to $\mathbb{Q}_2(\sqrt[3]{2})$, then $G_K(8)=32$. If neither completion occurs, then $G_K(8)\leqslant 25$, and $G_K(8)\leqslant 19$ when all dyadic residue degrees are at least two. So the only values above $25$ are $32$ and $35$, and both occur.

The conditional values in the last column of Table~\ref{tab:intro-octic} do not depend on \cite{Dav2026,DW2026}. They follow from Theorem~\ref{nf:th:main} and the computations of local widths in \S\ref{nf:sec:finite}. The same phenomenon persists at higher powers of two: the conjecture gives both $G(16)=64$ and $G_{\mathbb{Q}(\sqrt[7]{2})}(16)=69$.

The excess over $4k$ is not confined to eighth powers. In the following theorem, which is unconditional, the ramification index grows with $k$.

\begin{theorem}\label{nf:th:obstruction}
Let $k=2^a\geqslant 8$, put $e=k/2-1$, and let $K_k=\mathbb{Q}(2^{1/e})$. At the unique dyadic place of $K_k$ there is an eligible congruence class requiring at least $4k+3$ powers, even when every summand is allowed an arbitrary integral root. In particular, one has
\[
\sup_K\Gamma_{0,K}(k)\geqslant w_k(\mathbb{Z}_2[2^{1/e}])\geqslant 4k+3\quad\text{and}\quad G_{K_k}(k)\geqslant 4k+3.
\]
\end{theorem}

For $k\geqslant 256$, Proposition~\ref{nf:pr:eleven} raises $4k+3$ to $4k+11$. Nonetheless the field-uniform local estimate \cite[Theorem~5.36]{Dav2026}, combined with \eqref{nf:eq:main}, gives the limiting coefficient
\[
\limsup_{k\to\infty}\frac{\sup_KG_K(k)}{k}=4
\]
under weak Bombieri--Lang (Corollary~\ref{nf:co:asym}).

\subsection{The method}\label{ss:method}
The proof of Theorem~\ref{nf:th:moment} follows \cite{DW2026BL}. At the critical index, the equation $x_1^k+\dots+x_k^k=y_1^k+\dots+y_k^k$ defines a smooth hypersurface in $\mathbb{P}^{2k-1}$ with canonical bundle $\mathcal{O}(-k)$. This is a Fano variety, and weak Bombieri--Lang says nothing about it. Manin's conjecture (see \cite{Bro2009}) suggests the exponent $k$ for the number of its points of height at most $P$ on a suitable open subset. The integral count must also cover the excluded locus, which contains the linear spaces obtained by permuting the coordinates on one side of the equation.

Instead, a block of $k$ of the $2k$ variables is written as $x=c+L(u)$. Here $L\colon\mathbb{A}^D\to\mathbb{A}^k$ is a fixed diagonal map of degree $d$ in $D=dk-2$ variables, and $c$ is an integral translate. For a fixed translate and a fixed value of the block, the points $u$ lie on a hypersurface of degree $dk$ in $\mathbb{P}^D$. The choice of $D$ makes this hypersurface a variety of general type \cite[Proposition~3.1]{DW2026BL}. A uniform version of weak Bombieri--Lang bounds the number of its rational points in a fixed open set. Counting the lifts $u$ and the translates $c$ then shows that, outside a fixed hypersurface, a block takes each value $O(P^{2/d})$ times.

Over a number field three points need attention. The conjecture is needed over $K$, and Lemma~\ref{nf:l:descent} deduces this from the conjecture over $\mathbb{Q}$. The uniformity statement of \cite[\S2]{DW2026BL} is needed over $K$ (Proposition~\ref{prop:uniform}). Finally, the lifts and the translates must be counted in the boxes $\mathcal{B}(P)$ (\S\ref{sec:count}). We do not repeat the arguments of \cite{DW2026BL}, and give only the changes.

In \S\ref{nf:sec:analytic} we apply the circle method over $K$ to prove \eqref{nf:eq:main}. In \S\ref{nf:sec:density} we treat almost all targets (Theorem~\ref{nf:th:almost}), which gives \eqref{nf:eq:density-main}. The remaining sections concern the local widths. In \S\ref{sec:fieldconseq} we combine Theorem~\ref{nf:th:main} with results from \cite{Dav2026,DW2026}. Theorem~\ref{nf:th:obstruction} is proved in \S\ref{nf:sec:dyadic}, exact widths are computed in \S\ref{nf:sec:finite}, and \S\ref{sec:questions} records two open questions.

Work on this paper was conducted while the second author was supported by NSF grant \mbox{DMS-2502625}.

\section{Weak Bombieri--Lang over number fields}\label{sec:uniform}

Throughout, the letter $K$ denotes a number field with a fixed embedding in $\mathbb{C}$, and we write $\mathrm{BL}(K)$ for the statement of Conjecture~\ref{conj:BL} with $K$ in place of $\mathbb{Q}$. As in \cite[\S2]{DW2026BL}, a geometrically integral projective variety is of \emph{general type} if a smooth projective model has big canonical bundle.

We use the Lang map of Abramovich \cite[Theorem~1.1]{Abr1997a}. Let $C$ be an irreducible variety over a field $k_0$ of characteristic zero. Then there is a dominant rational map $C\dashrightarrow\mathcal{L}(C)$, defined over $k_0$, to a variety of general type, with the following property. For every field $k_1\supseteq k_0$, each dominant rational map from $C_{k_1}$ to a variety of general type over $k_1$ factors uniquely through it.

\begin{lemma}\label{nf:l:descent}
If $\mathrm{BL}(\mathbb{Q})$ holds, then $\mathrm{BL}(K)$ holds for every number field $K$.
\end{lemma}

\begin{proof}
Suppose that $Z/K$ is a counterexample, so that $Z(K)$ is Zariski dense in $Z$. Let $R=\mathrm{Res}_{K/\mathbb{Q}}Z$ be the Weil restriction, so that $R(\mathbb{Q})=Z(K)$, and let $C$ run over the irreducible components of the Zariski closure of $R(\mathbb{Q})$ in $R$. The rational points of each $C$ are dense in $C$. In particular, the variety $C$ is geometrically integral, since otherwise its rational points would lie in the union of the pairwise intersections of its conjugate geometric components, which is a proper closed subset. The canonical morphism $R_K\to Z$ maps $R(\mathbb{Q})$ onto $Z(K)$, which is dense in $Z$, so its restriction to some $C_K$ is dominant. By the universal property of the Lang map, this dominant map to a variety of general type factors through $\mathcal{L}(C)_K$. Hence $\dim\mathcal{L}(C)\geqslant\dim Z>0$. The image of $C(\mathbb{Q})$ is dense in $\mathcal{L}(C)$, so a smooth projective model of $\mathcal{L}(C)$ has a Zariski dense set of rational points. This contradicts $\mathrm{BL}(\mathbb{Q})$.
\end{proof}

The uniformity statement of \cite{DW2026BL} is therefore available over $K$.

\begin{proposition}\label{prop:uniform}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $T$ be a geometrically integral variety over $K$, and let $\mathcal{Y}\subseteq\mathbb{P}^N\times T$ be a closed subscheme. Let $T_0\subseteq T$ be a dense open subset over which the fibres $\mathcal{Y}_t$ are geometrically integral, of positive dimension and of general type, and let $\mathcal{Y}^\circ$ be the irreducible component of $\mathcal{Y}$ dominating $T$. Then there exist a dense open subset $U\subseteq\mathcal{Y}^\circ$ lying over $T_0$ and a constant $C_0$ such that
\[
\#\bigl(\mathcal{Y}_t(K)\cap U\bigr)\leqslant C_0\qquad(t\in T(K)).
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{nf:l:descent} the statement $\mathrm{BL}(K)$ holds. The proposition is then \cite[Proposition~2.1]{DW2026BL} with $K$ in place of $\mathbb{Q}$, and the proof given there applies; see \cite[Remark~2.4]{DW2026BL}.
\end{proof}

\section{The critical moment}\label{sec:count}

Fix integers $k\geqslant 3$ and $d\geqslant 2$ and a diagonal form $F(x)=\sum_{i=1}^ka_ix_i^k$ with $a_i\in K^\times$, and put $D=dk-2$. We recall the construction of \cite[\S3]{DW2026BL}. Let $(b_{ih})$ be a $k\times D$ matrix of rational integers that satisfies the conditions (B1) and (B2) of \cite[\S3]{DW2026BL} relative to $F$. Each of these conditions defines a nonempty Zariski open set of matrices, so there are such matrices. Explicitly, one may take $b_{ih}=(ph)^{i-1}$, where $p>D$ is a rational prime lying below a prime ideal $\mathfrak{p}$ of $\mathcal{O}$ at which $k$ and the $a_i$ are units. The verification in \cite[Remark~3.3]{DW2026BL} applies, with the completion of $\mathcal{O}$ at $\mathfrak{p}$ in place of $\mathbb{Z}_p$, and with reduction modulo $\mathfrak{p}$ in place of reduction modulo $p$. Put
\[
L_i(u)=\sum_{h=1}^Db_{ih}u_h^d\qquad(1\leqslant i\leqslant k),
\]
write $L=(L_1,\dots,L_k)$, and for $(c,t)\in\mathbb{A}^k\times\mathbb{A}^1$ let
\[
Y_{c,t}=\bigl\{[u:w]\in\mathbb{P}^D:F\bigl(L(u)+cw^d\bigr)=tw^{dk}\bigr\}.
\]
This is the hypersurface $Y_{c,n}$ of \cite[(3.1)]{DW2026BL} with $n=t$. We have renamed the level, because $n$ now denotes the degree of $K$. By \cite[Proposition~3.1 and Remark~3.4]{DW2026BL}, there is a dense open subset $T_0$ of $\mathbb{A}^{k+1}$, defined over $K$ and contained in $\{t\ne 0\}$, such that $Y_{c,t}$ is geometrically integral and of general type for $(c,t)\in T_0$.

\begin{lemma}\label{lem:block}
Assume weak Bombieri--Lang over $\mathbb{Q}$. There is a nonzero polynomial $H\in K[x_1,\dots,x_k]$, depending only on the field $K$, the form $F$ and the degree $d$, with
\[
\#\{x\in\mathcal{B}(P)^k:\ F(x)=\nu\ \text{and}\ H(x)\ne 0\}\ll_{K,F,d}X^{2/d}
\]
uniformly for $\nu\in K$ and $P\geqslant 1$.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~4.1]{DW2026BL}. Let $\mathcal{Y}\subseteq\mathbb{P}^D\times\mathbb{A}^{k+1}$ be the family of the hypersurfaces $Y_{c,t}$. As in \cite{DW2026BL}, it is irreducible, and its chart $w\ne 0$ is the graph of $(c,u)\mapsto(c,F(L(u)+c))$, which we identify with $\mathbb{A}^{k+D}$. By Proposition~\ref{prop:uniform}, applied with $T=\mathbb{A}^{k+1}$ and the open set $T_0$, there are a dense open subset $U\subseteq\mathcal{Y}$ lying over $T_0$ and a constant $C_0$ such that
\[
\#\bigl(Y_{c,t}(K)\cap U\bigr)\leqslant C_0\qquad\bigl((c,t)\in K^{k+1}\bigr).
\]
Choose a nonzero polynomial $g\in K[c,u]$ that vanishes on the complement of $U$ in $\mathbb{A}^{k+D}$. Since $(x,u)\mapsto(x-L(u),u)$ is an automorphism of $\mathbb{A}^{k+D}$, the polynomial
\[
g(x-L(u),u)=\sum_\mu H_\mu(x)u^\mu
\]
is nonzero. Let $\beta$ be its total degree in $u$, and let $H$ be one of its nonzero coefficients $H_\mu$.

The count is now made in boxes. Let $\mathcal{A}$ be the set in the statement, and put
\[
Q=\#\mathcal{B}(P^{1/d}),
\]
so that $Q\asymp_KX^{1/d}$. We may suppose that $Q\geqslant 2\beta$. Let $x\in\mathcal{A}$. The polynomial $u\mapsto g(x-L(u),u)$ is nonzero of degree at most $\beta$. By the Schwartz--Zippel lemma it vanishes at no more than $\beta Q^{D-1}$ points of $\mathcal{B}(P^{1/d})^D$. Hence at least $\tfrac12Q^D$ points $u\in\mathcal{B}(P^{1/d})^D$ satisfy $(x-L(u),u)\in U$. For each of them put $c=x-L(u)$. The $b_{ih}$ are rational integers and $\|u_h^d\|_\infty\leqslant P$, so that $c\in\mathcal{B}(C_2P)^k$ with $C_2=1+\max_i\sum_h|b_{ih}|$. Moreover, the point $[u:1]$ is a $K$-point of $Y_{c,\nu}$ lying in $U$, and for each $c$ there are at most $C_0$ such points. Since the pair $(c,u)$ determines $x$, counting the pairs in two ways gives
\[
\tfrac12Q^D\,\#\mathcal{A}\leqslant C_0\,\#\mathcal{B}(C_2P)^k\ll_KX^k .
\]
As $Q^D\asymp X^{D/d}=X^{k-2/d}$, it follows that $\#\mathcal{A}\ll X^{2/d}$. The bounded range of $P$ in which $Q<2\beta$ is absorbed into the implied constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nf:th:moment}]
We follow the proof of \cite[Theorem~4.3]{DW2026BL}. For each $k$-element subset $J\subseteq\{1,\dots,2k\}$, let $H_J$ be the polynomial supplied by Lemma~\ref{lem:block} for the coefficients $(a_i)_{i\in J}$. Consider first the solutions $z$ with $H_J(z_J)\ne 0$ for a given $J$. The $k$ coordinates outside $J$ may be chosen in $O(X^k)$ ways, and they fix the value $h-\sum_{i\notin J}a_iz_i^k$ of $\sum_{i\in J}a_iz_i^k$. By Lemma~\ref{lem:block}, the number of such solutions is $O(X^{k+2/d})$.

The remaining solutions lie on the variety
\[
\mathcal{E}=\{z\in\mathbb{A}^{2k}:H_J(z_J)=0\text{ for all }J\}.
\]
As in \cite{DW2026BL}, on each irreducible component of $\mathcal{E}$ every $k$ of the coordinate functions are algebraically dependent, so $\mathcal{E}$ has dimension at most $k-1$. It remains to note that a fixed affine variety of dimension $r$ contains $O(X^r)$ points of $\mathcal{B}(P)^{2k}$. Indeed, each of its components has a linear projection to $\mathbb{A}^r$, with rational integral coefficients, that is finite on it. This projection maps $\mathcal{B}(P)^{2k}$ into $\mathcal{B}(C_3P)^r$, which has $O(X^r)$ elements, and its fibres on the component have bounded cardinality by B\'ezout's theorem. Thus $\mathcal{E}$ contributes $O(X^{k-1})$.
\end{proof}

For the analytic applications, let $\mathrm{Tr}\colon V\to\mathbb{R}$ be the trace, put $e_K(y)=e(\mathrm{Tr}\,y)$ for $y\in V$, and let $\mathbb{T}=V/\mathfrak{D}^{-1}$ with Haar probability measure, where $\mathfrak{D}^{-1}$ is the codifferent of $\mathcal{O}$. The characters of $\mathbb{T}$ are the functions $\alpha\mapsto e_K(\alpha\nu)$ with $\nu\in\mathcal{O}$. By orthogonality, Theorem~\ref{nf:th:moment} with $k$ coefficients equal to $+1$ and $k$ equal to $-1$ gives
\begin{equation}\label{nf:eq:Kstar}
M_{K,k}(P)=\int_{\mathbb{T}}\Bigl|\sum_{x\in\mathcal{B}(P)}e_K(\alpha x^k)\Bigr|^{2k}\,\mathrm{d}\alpha\ll_{K,k,d}X^{k+2/d},
\end{equation}
so that $M_{K,k}(P)\ll_{K,k,\eta}X^{k+\eta}$ for each $\eta>0$. The diagonal alone has order $X^k$. By expanding the even moment, one sees that the same bounds hold when the terms of the sum carry arbitrary complex weights of modulus at most one. In the balanced target regions $P^k\mathcal{C}$ of \S\ref{nf:sec:density}, the number of targets is comparable to $X^k$. So the sum, over these targets, of the squares of the numbers of representations as a sum of $k$ $k$-th powers with roots in $\mathcal{B}(P)$ is $O((X^k)^{1+2/(dk)})$. For $k=8$ the choices $d=2$ and $d=3$ give the exponents $9/8$ and $13/12$ over every number field.

\section{The circle method over a number field}\label{nf:sec:analytic}
We now prove \eqref{nf:eq:main}. The minor arcs are treated with one-variable Weyl estimates, so that the number of variables needed depends only on the critical moment \eqref{nf:eq:Kstar}.
Fix a smooth nonnegative weight $w$ on $V$, compactly supported
away from zero at every place and in positive intervals at real
places. Put $f(\alpha)=\sum_{x\in\mathcal{O}}w(x/P)e_K(\alpha x^k)$.
Normalize measure on $V$ so that $\mathcal{O}$ has covolume one, and use
the dual measure on its frequency space. For
$\gamma\in K/\mathfrak{D}^{-1}$, let $\mathfrak{q}_\gamma$ be the ideal $\{a\in\mathcal{O}:a\gamma\in\mathfrak{D}^{-1}\}$, write $Q_\gamma=\mathrm{N}\mathfrak{q}_\gamma$ for its norm, and put
\[
 S(\gamma)=\frac1{Q_\gamma}\sum_{z\bmod\mathfrak{q}_\gamma}e_K(\gamma z^k).
\]
The character of conductor $\mathcal{O}$ is included, with $S(0)=1$.

\begin{lemma}\label{nf:l:arcs}
Fix $0<\rho<1/(4(n+6))$. Take as major arcs the sets of $\alpha\in\mathbb{T}$ defined by the conditions $Q_\gamma\leqslant P^\rho$ and $\|\alpha-\gamma\|_\infty\leqslant P^{-k+\rho}$, allowing period translates. For large $P$ they are disjoint.
On their complement $\mathfrak m$ one has
$\sup_{\mathfrak m}|f|\ll X^{1-\sigma}$ for some
$\sigma=\sigma(K,k,\rho)>0$. On the arc of $\gamma$, writing
$\beta=\alpha-\gamma$, one has
\begin{equation}\label{nf:eq:arc}
 f(\gamma+\beta)
 = X S(\gamma) I(P^k\beta)+O(P^{n-1+2\rho}),
\end{equation}
where $I(t)=\int_V w(z)e_K(t z^k)\,\mathrm{d}z$.
\end{lemma}
\begin{proof}
Choose $n$ primitive lattice directions $u_j\in\mathcal{O}$ for which
$u_j^k$ form a $\mathbb{Q}$-basis of $K$. The polarization identity
expresses $k!x$ as an integral combination of powers using the
inputs $x,1,\ldots,1$. Dividing each chosen root by its integral
coordinate gcd makes it primitive and preserves independence.
For each $j$, slice in lattice lines of direction $u_j$.
There are $O(P^{n-1})$ lines and the leading coefficient of every
one-dimensional phase is $\theta_j=\mathrm{Tr}(\alpha u_j^k)$.
Partial summation controls the smooth weights on each line with
bounded total variation.

Choose $0<\delta<\rho/(2n^2)$ and $H_0=\lceil P^{k-\delta}\rceil$.
Dirichlet approximation gives integers $a_j$ and $q_j$ with $1\leqslant q_j\leqslant H_0$ and $(a_j,q_j)=1$ for which $|q_j\theta_j-a_j|\leqslant H_0^{-1}$.
In particular, one has $|\theta_j-a_j/q_j|\leqslant q_j^{-2}$.
If some $q_j>P^\delta$, Weyl's inequality
\cite[Lemma~2.4]{Vau1997} gives a line sum
$\ll P^{1-\delta/2^{k-1}+\varepsilon}$, uniformly in the lower
coefficients and the subinterval. For an interval of length
$N\leqslant CP$ this follows by inserting $N$ in the Weyl inequality
and then enlarging to $CP$, since $k/2^{k-1}\leqslant1$.
Summing the lines gives a power saving.
Otherwise solve the $n$ trace equations
$\mathrm{Tr}(\gamma u_j^k)=a_j/q_j$. The solution belongs to $K$, and
$\|\alpha-\gamma\|_\infty\ll P^{-k+\delta}$.
If $H=[\mathcal{O}:\sum_j\mathbb{Z} u_j^k]$, then
$H(\prod_jq_j)\gamma\in\mathfrak{D}^{-1}$. Thus
$Q_\gamma\leqslant(H\prod_jq_j)^n\ll P^{n^2\delta}$,
which puts $\alpha$ on the stated arcs.

The integer $Q_\gamma$ belongs to $\mathfrak{q}_\gamma$. Two distinct
centers have distance $\gg_K(Q_\gamma Q_{\gamma'})^{-1}$ modulo
periods by the minimum length in $\mathfrak{D}^{-1}$, proving disjointness.
For \eqref{nf:eq:arc} sum by residue classes modulo $Q_\gamma\mathcal{O}$.
Comparing each weighted class sum with its lattice integral costs
in total
$O(Q_\gamma P^{n-1}(1+P^k\|\beta\|_\infty))$, by tiling with
basis parallelepipeds and bounding first derivatives. The class
average is precisely $S(\gamma)$.
\end{proof}

\begin{lemma}\label{nf:l:complete}
For every $\eta>0$ one has
\[
|S(\gamma)|\ll_{K,k,\eta}Q_\gamma^{-1/k+\eta}.
\]
In particular, the sum $\sum_\gamma |S(\gamma)|^b$ converges whenever $b>2k$.
\end{lemma}
\begin{proof}
The ideal $\mathfrak{q}_\gamma$ is the denominator of the fractional ideal $\gamma\mathfrak{D}$. The first assertion is therefore Hua's estimate for complete exponential sums over a number field \cite[Theorem~1]{Hua1951}, applied to the polynomial $\gamma x^k$. For the second assertion, note that at most $\mathrm{N}\mathfrak{q}$ classes $\gamma$ have $\mathfrak{q}_\gamma=\mathfrak{q}$. Hence
\[
\sum_\gamma|S(\gamma)|^b\ll\sum_{\mathfrak{q}}(\mathrm{N}\mathfrak{q})^{1-b/k+b\eta},
\]
where $\mathfrak{q}$ runs over the nonzero ideals of $\mathcal{O}$. Since $b/k>2$, the last sum converges when $\eta$ is small enough.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nf:th:main}, apart from \eqref{nf:eq:density-main}]
The weight $w(x/P)$ is bounded, and it is supported on $\mathcal{B}(CP)$ for a suitable constant $C$. So the bound \eqref{nf:eq:Kstar} applies to $f$. For $s>2k$, Lemma~\ref{nf:l:arcs} and \eqref{nf:eq:Kstar} give
\[
 \int_{\mathfrak m}|f|^s
 \ll X^{(s-2k)(1-\sigma)+k+\eta}=o(X^{s-k})
\]
on choosing $\eta<(s-2k)\sigma$. The arc measure is
$\ll P^{-nk+(n+2)\rho+\varepsilon}$, since the number of centers with
$Q_\gamma\leqslant T$ is $O_{K,\varepsilon}(T^{2+\varepsilon})$. Replacing the
$s$-th power in the integral using \eqref{nf:eq:arc} costs
$O(P^{n(s-k)-1+(n+4)\rho+\varepsilon})$. The pushforward of $w(z)\,\mathrm{d}z$
under $z\mapsto z^k$ has a smooth compactly supported density
because the differential is invertible on the support. Its Fourier
transform $I(t)$ is therefore rapidly decreasing.
Lemma~\ref{nf:l:complete} and Fourier inversion yield
\begin{equation}\label{nf:eq:asymptotic}
 R_{s,w}(\nu;P)=X^{s-k}
 \mathfrak S_s(\nu)\,J_{s,w}(\nu/P^k)+o(X^{s-k}),
\end{equation}
where $\mathfrak S_s(\nu)=\sum_\gamma S(\gamma)^s e_K(-\gamma\nu)$. Here $R_{s,w}$ counts ordered integral roots with the product
weight and $J_{s,w}$ is the $s$-fold convolution of the
pushforward density. The tail estimates are uniform in $\nu$.

By character orthogonality the series factors over $v$, the
factor at $v$ being the limit of $q^{-h(s-1)}$ times the
number of solutions modulo $\pi^h$. The sum of the absolute
prime-power tails is finite uniformly in $\nu$. All sufficiently
large places therefore give a product bounded below independently
of $\nu$. At each of the remaining places a primitive solution
has a partial derivative of valuation $r=v_\pi(k)$. Constrain the
other $s-1$ coordinates modulo $\pi^{2r+1}$ and lift the selected
coordinate by Hensel's lemma. This bounds the factor below by
$q^{-(2r+1)(s-1)}$. Hence $\mathfrak S_s(\nu)\gg_{K,k,s}1$ for
$s\geqslant\Gamma_{0,K}(k)$ and $\nu\in J_k(\mathcal{O})$.

Take $P=|\mathrm{N}\nu|^{1/(nk)}$. By Dirichlet's unit theorem, the
vectors $(k\log|u|_v)_v$ of totally positive units form a full
lattice in $\sum_v [K_v:\mathbb{R}]\,t_v=0$. Multiplying by $u^k$
balances $\nu$ so that all components of $\nu/P^k$ stay in a
compact set away from zero, positive at real places. Near each
such $\xi$, choose $w>0$ at a placewise root of $\xi/s$,
positive at the real places. The inverse function theorem gives
$J_{s,w}\gg1$ on a neighborhood. A finite cover and
\eqref{nf:eq:asymptotic} give a representation. Dividing the roots
by $u$ preserves the required signs and the inequalities
$|x_i|_v\ll|\nu|_v^{1/k}$.

Finally, a missed local target lies in an open congruence class,
since the local sumset is compact. The projection of $J_k(\mathcal{O})$
is dense in $J_k(A_v)$ by approximation of individual roots.
Lift the class and add positive rational integers divisible by a
sufficiently large modulus. They belong to $J_k(\mathcal{O})$, and the
resulting targets have arbitrarily large norm and are eventually
totally positive. This proves $W_K(k)\leqslant G_K(k)$.
\end{proof}

\begin{remark}\label{rem:fixed}
For each $s>2k$ the proof above uses Theorem~\ref{nf:th:moment} with a single value of $d$, which depends on $s$ and $\sigma$. For eighth powers a small value suffices, given the estimates of \cite{Dav2026}. The field estimate \cite[Lemma~11.1]{Dav2026} gives an unconditional bound $O_\varepsilon(X^{63+\varepsilon})$ for the $72$nd moment of $f$ off the broad major arcs defined there, and it prunes those arcs to their central core at every order $s>16$. For $16<s<72$ put $\lambda=(s-16)/56$. By H\"older's inequality, this bound and \eqref{nf:eq:Kstar} give a saving of $\lambda-(1-\lambda)(2/d)-\varepsilon$ in the exponent, relative to $X^{s-8}$, off the broad arcs. For $s=32$ and $d=6$ the saving is $1/21-\varepsilon$. So $d=6$ suffices for the conditional $32$-summand assertions, in any field whose primitive width is at most $32$. For $s=35$ and $d=4$ the saving is $1/112-\varepsilon$.
\end{remark}

\section{Almost all targets}\label{nf:sec:density}
Let $\mathcal C\subset V$ be a bounded Jordan measurable set of
positive volume, with closure in the positive cone and away from
zero at every place. Relative density refers to the eligible lattice
points in $P^k\mathcal C$ as $P\to\infty$. Write $A_K(k)$ for the
least $s$ giving density one in every such region, with the root
conditions of Theorem~\ref{nf:th:main}. For $\mathcal{S}_{s,v}=\{\sum_{i=1}^s x_i^k:x_i\in A_v\}$,
normalize additive Haar measure $\mu_v$ by $\mu_v(A_v)=1$.

\begin{theorem}\label{nf:th:almost}
Assume weak Bombieri--Lang over $\mathbb{Q}$. For every integer $s\geqslant k+1$, the relative
density of targets represented by at most $s$ powers exists and equals
\begin{equation}\label{nf:eq:dprod}
       \prod_{v\nmid\infty}
       \frac{\mu_v(\mathcal{S}_{s,v})}{\mu_v(J_k(A_v))}.
\end{equation}
Only finitely many factors differ from one.
\end{theorem}
\begin{proof}
We use a mean-square singular series to include the endpoint $s=k+1$.
On the profinite completion $\widehat{\mathcal{O}}=\prod_v A_v$, use
probability Haar measure. Its characters are indexed by $K/\mathfrak{D}^{-1}$.
By Lemma~\ref{nf:l:complete}, the sum $\sum_\gamma|S(\gamma)|^{2s}$ converges.
The periodic polynomials
\[
 \Delta_T(\nu)=\sum_{Q_\gamma\leqslant T} S(\gamma)^s e_K(-\gamma\nu)
\]
converge in $L^2(\widehat{\mathcal{O}})$ to a function $\Delta$. For each place,
the local density $\Delta_v$ is nonnegative of mean one. It is the
inverse Fourier series of the local $s$-fold power distribution.
At each fixed $v$ this series is absolutely convergent. Indeed, let $q$ be the cardinality of the residue field at $v$. By Lemma~\ref{nf:l:complete}, the characters whose conductor is the $h$-th power of the prime ideal at $v$ contribute $O(q^{h(1-s/k+s\eta)})$ for each $\eta>0$, and $s>k$. Thus
$\Delta_v$ is also the limit of the normalized congruence counts.
It vanishes off $\mathcal{S}_{s,v}$ and is positive at all nonzero points
of $\mathcal{S}_{s,v}$, since every representation of a nonzero target has
a nonzero root to which Hensel's lemma applies at sufficiently high precision. For all
sufficiently large $q$ every residue class has a primitive
solution. Indeed level-one character summation gives
$q^{s-1}+O_{k,s}(q^{s/2})$ solutions, of which at most one is
the zero vector, and the residue characteristic is prime to $k$.

Independence of the local coordinates and Plancherel give
\[
 \sum_v\mathbb E|\Delta_v-1|^2
 =\sum_v\ \sum_{\substack{\gamma\ne0\\
              \text{conductor a power of }v}} |S(\gamma)|^{2s}<\infty .
\]
By the Chinese remainder theorem, one has $S(\gamma_1+\gamma_2)=S(\gamma_1)S(\gamma_2)$ when the conductors of $\gamma_1$ and $\gamma_2$ are coprime. So the product of the $\Delta_v$ over a finite set of places is the partial sum of the Fourier series of $\Delta$ over the characters whose conductors are supported on that set. Hence the finite products of the $\Delta_v$ converge to $\Delta$ in $L^2$.
The centered independent series $\sum_v(\Delta_v-1)$ converges almost
surely by the square-summable variance criterion, and
$\sum_v|\Delta_v-1|^2<\infty$ almost surely. Expanding $\log(1+t)$
on the tail shows that the infinite product $\prod_v\Delta_v$ converges almost surely, and that it is strictly positive wherever
all its factors are positive, up to a null set. Since the finite products also converge to $\Delta$ in $L^2$, the infinite product equals $\Delta$ almost everywhere. Thus
$\mu(\Delta>0)=\prod_v\mu_v(\mathcal{S}_{s,v})$.

We relate this profinite statement to the archimedean count. For
each fixed upper bound $T$ on the conductor and a fixed weight,
Bessel's inequality on $\mathbb{T}$ gives
\begin{align}
 \limsup_{P\to\infty}X^{-k}\!
 \sum_{\nu\in\mathcal{O}\cap P^k\mathcal C}
 \left|X^{k-s}R_{s,w}(\nu;P)
       -J_{s,w}(\nu/P^k)\Delta_T(\nu)\right|^2
 \ll_{\mathcal C,w}\sum_{Q_\gamma>T}|S(\gamma)|^{2s}.
 \label{nf:eq:bessel}
\end{align}
In detail, the number $R_{s,w}(\nu;P)$ is the coefficient of the character $\alpha\mapsto e_K(\alpha\nu)$ in the Fourier expansion of $f^s$ on $\mathbb{T}$. By Bessel's inequality, the sum over $\nu\in\mathcal{O}$ of the squared moduli of the Fourier coefficients of a function on $\mathbb{T}$ is at most the integral of its squared modulus. We apply this to the difference between $f^s$ and its model on the major arcs. On the minor arcs the $2s$-th moment of $f$ is $o(X^{2s-k})$, by the critical moment and since $2s>2k$. On the major arcs, replacing $f^s$ by its model from \eqref{nf:eq:arc} costs
\[
O(X^{2s-k}P^{-2+(n+6)\rho+\varepsilon})
\]
in squared norm. The arcs of conductor exceeding $T$ then contribute at most
\[
X^{2s-k}\|I\|_{2s}^{2s}\sum_{Q_\gamma>T}|S(\gamma)|^{2s}.
\]
For the finitely many other centers we may extend the singular
integral to all of $V$ by rapid decay, uniformly in the target.
These bounds prove \eqref{nf:eq:bessel}.

On each of a finite set of Jordan subregions choose $w$ with
$J_{s,w}\geqslant c>0$. For fixed $T$, the value of $\Delta_T(\nu)$ depends only on the residue class of $\nu$ modulo $m\mathcal{O}$, for a suitable positive integer $m$. These classes are equidistributed in each dilated subregion. Indeed, if $\mathcal{C}'$ is a Jordan measurable set of volume $\mathrm{vol}(\mathcal{C}')$, then each coset of $m\mathcal{O}$ contains
\[
\mathrm{vol}(\mathcal{C}')X^k/m^n+o(X^k)
\]
points of $P^k\mathcal{C}'$. For any $\delta>0$, targets with $\Delta_T>2\delta$ and no
representation have upper density bounded by the right hand side
of \eqref{nf:eq:bessel} times $O((c\delta)^{-2})$.
The difference between $\{\Delta>3\delta\}$ and the portion covered by
$\{\Delta_T>2\delta\}$ has measure at most
$\delta^{-2}\|\Delta-\Delta_T\|_2^2$. Let $T\to\infty$, then
$\delta\downarrow0$. The resulting lower density among all
$\mathcal{O}$-targets is at least $\mu(\Delta>0)$. For the reverse inequality,
representation implies membership in each compact $\mathcal{S}_{s,v}$.
Approximate these sets from outside by finite congruence classes
and use equidistribution.

Polarization gives $k!\mathcal{O}\subset J_k(\mathcal{O})$. The closure of
$J_k(\mathcal{O})$ is $\prod_v J_k(A_v)$ by simultaneous approximation
of a local root at one place and zero at the other finitely many
places. Dividing by the density of this finite-index lattice yields
\eqref{nf:eq:dprod}. A missed ordinary local class has positive
relative measure, proving \eqref{nf:eq:density-main}.
\end{proof}

For example, if $2$ splits completely in $K$, then for
$9\leqslant s<32$ the octic density is
\[
              \left(\frac{s}{32(1-2^{-8})}\right)^n .
\]
Indeed the primitive sums in $\mathbb{Z}_2$ occupy precisely the residues
$1,\ldots,s$ modulo $32$. Tuples of even roots contribute $2^8$
times the same local sumset, with disjoint shells, and the odd
places already admit primitive representations with nine roots.
At $s=16$ this yields $(128/255)^n$. For $n\geqslant2$ the
proportion is below one half. Nonetheless, under weak Bombieri--Lang, every sufficiently large
eligible target is a sum of at most $32$ eighth powers, by Theorem~\ref{nf:th:main} and the local computations of \S\ref{nf:sec:finite}.

\section{Local widths and further consequences}\label{sec:fieldconseq}

Theorem~\ref{nf:th:main} separates the analytic threshold from the local conditions. In this section we combine it with information about the local widths. Apart from Theorem~\ref{nf:th:obstruction}, which is proved in \S\ref{nf:sec:dyadic}, the local and unconditional inputs of this section come from the first author's work on the Waring--Siegel problem. We use version~4 of that work \cite{Dav2026} throughout, with one exception. The bound $G_K(8)\leqslant 33$, for fields having no dyadic completion isomorphic to $\mathbb{Q}_2(\sqrt[3]{2})$, is proved in its joint revision, version~5 \cite{DW2026}. Every statement of this section depends on these inputs. The proofs in the other sections do not use this section. A congruence obstruction at a single completion gives a lower bound over the global field, because its eligible residue class has totally positive representatives of arbitrarily large norm; see the end of the proof of Theorem~\ref{nf:th:main} in \S\ref{nf:sec:analytic}.

In the fields of Theorem~\ref{nf:th:obstruction} the ramification index grows with $k$. For a fixed field an eventual $4k$ upper bound for the local width is known \cite[Theorem~5.34]{Dav2026}. The question raised in the introduction of \cite{Dav2026}, and in the discussion preceding its Appendix~A, concerns a cutoff independent of the field.

\begin{corollary}\label{nf:co:asym}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Then
\[
 \limsup_{k\to\infty}\frac{\sup_K G_K(k)}{k}
 =\lim_{a\to\infty}\frac{\sup_K G_K(2^a)}{2^a}=4.
\]
Among the exponents $k$ with $3\leqslant k\leqslant y$, at most $O(\log(2y))$ fail the
bound $G_K(k)\leqslant2k+1$ for some number field. The powers of two
give a matching lower order for the number of such exponents.
For each fixed $K$, the bound $G_K(k)\leqslant2k+1$ holds for all
sufficiently large $k$ that are not powers of two. The same
cutoff works throughout any specified family in which the absolute
ramification indices are bounded at each fixed residue cardinality,
in particular throughout all fields of bounded degree.
\end{corollary}
\begin{proof}
The field-uniform local estimate is
$\sup_K\Gamma_{0,K}(k)\leqslant(4+o(1))k$ \cite[Theorem~5.36]{Dav2026}.
The rational dyadic obstruction already gives $4k$ along the powers
of two. Apply \eqref{nf:eq:main}. For the count of exceptional exponents
use the local sparsity theorem of \cite{Dav2026} with $t=2$.
For the fixed-field conclusion the local limsup off the powers of
two is at most $3/2$, by the fixed-field local analysis in
\cite[\S5]{Dav2026}. For the family assertion, Theorem~5.34 of
\cite{Dav2026} bounds $\Gamma_{0,K}(k)$ by
$\max\{2k,\Gamma_{0,\mathbb{Q}}(k)\}$ uniformly beyond a family-dependent
cutoff. The rational primitive width is at most $2k$ off the
powers of two \cite[\S8]{VW2002}.
\end{proof}

In particular, for any fixed degree bound $n_0\geqslant1$ and all
sufficiently large $k$, the supremum of $G_K(k)$ over
$[K:\mathbb{Q}]\leqslant n_0$ is at most $2k+1$ off the powers of two
and is exactly $4k$ on the powers of two. For the latter,
the rational field attains the family upper bound.

Even with unrestricted ramification one has the conditional estimate
\[
 \limsup_{\substack{k\to\infty\\ k\ \mathrm{not\ a\ power\ of\ two}}}
      \frac{\sup_K G_K(k)}k\leqslant\frac{32}{9}.
\]
Indeed the sharper clause of \cite[Theorem~5.36]{Dav2026} applies at
every place in these degrees. The $2k+1$ bound holds in every
field at each prime degree $k\geqslant3$, by the prime-exponent local
estimates of \cite[\S5.18]{Dav2026} and the cubic entry of Table~\ref{nf:tab:small}.

There is a fixed-field refinement. Put $C_K=\limsup_{k\to\infty}W_K(k)/k$.
The classification in \cite[\S5.4]{Dav2026} gives $C_K>1$, with
$C_K=4$ exactly when a dyadic place of residue field $\mathbb{F}_2$
satisfies $\log(1+\mathfrak p_v)\cap\mathbb{Q}_2=4\mathbb{Z}_2$. In every other
field $C_K\leqslant2$. Theorem~\ref{nf:th:main} therefore gives
\[
 \limsup_{k\to\infty}\frac{A_K(k)}k=C_K\quad\text{and}\quad
 C_K\leqslant\limsup_{k\to\infty}\frac{G_K(k)}k\leqslant\max\{2,C_K\}.
\]
In particular, one has $A_K(k)=W_K(k)$ whenever $W_K(k)\geqslant k+1$.
If $C_K=4$, the exact dyadic width at the place in the criterion
is $4k$ for all sufficiently large $k=2^a$, and the fixed-field
upper bound is also $4k$ \cite[\S\S4.3,5.19]{Dav2026}. Thus
$G_K(2^a)=4\cdot2^a$ eventually in every such field.
For each fixed $e\geqslant1$, \cite[Corollary~5.5]{Dav2026} and the
tame-place bound $k+1$ give the explicit instance
\[
 G_{\mathbb{Q}(2^{1/e})}(2^a)=4\cdot2^a
 \qquad\bigl(a\geqslant 2\lceil\log_2 e\rceil+3\bigr).
\]
These fixed-field assertions assume weak Bombieri--Lang. The
construction of Theorem~\ref{nf:th:obstruction} has $e=2^{a-1}-1$.

\begin{table}[htbp]\centering
\caption{Uniform bounds over all number fields. The unconditional
and local rows are taken from version~4 of the Waring--Siegel paper \cite{Dav2026}. Some local upper
bounds are sharp. The two conditional rows use
Theorem~\ref{nf:th:main}.}\label{nf:tab:small}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}\toprule
$k$&3&4&5&6&7&8&9&10&11&12&13\\\midrule
Unconditional $G_K(k)$&7&16&17&22&28&35&39&44&50&56&62\\
Primitive local upper bound&5&16&5&9&5&35&17&12&11&18&6\\
Under weak Bombieri--Lang&7&16&11&13&15&35&19&21&23&25&27\\
Almost all, conditional&5&16&6&9&8&35&17&12&12&18&14\\
\bottomrule\end{tabular}

\smallskip
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
$k$&14&15&16&17&18&19&20\\\midrule
Unconditional $G_K(k)$&68&74&85&86&92&98&104\\
Primitive local upper bound&51&42&85&17&85&19&87\\
Under weak Bombieri--Lang&51&42&85&35&85&39&87\\
Almost all, conditional&51&42&85&18&85&20&87\\
\bottomrule\end{tabular}
\end{table}

For eighth powers the field-uniform entry $35$ is already sharp.
The conditional gain lies in resolving individual fields. If one
dyadic completion is $\mathbb{Q}_2(\sqrt[3]{2})$, then $G_K(8)=35$
unconditionally \cite[Theorem~1.2 and Appendix~F]{DW2026}. If a dyadic completion is $\mathbb{Q}_2$
and none is the exceptional cubic completion, then $G_K(8)=32$
under weak Bombieri--Lang. If neither occurs, then $G_K(8)\leqslant25$, and this bound improves to
$19$ if all dyadic residue degrees are at least two.
These follow from the \emph{primitive local estimates in the proof}
of the octic density proposition \cite[\S8.4.2]{Dav2026}, also given in \cite[Appendix~F]{DW2026}, together
with \eqref{nf:eq:main}. Over $\mathbb{Z}_2$, a target congruent to $32$
modulo $64$ forces a positive multiple of $32$ odd roots.
The smaller exact values in Table~\ref{tab:intro-octic} are proved in \S\ref{nf:sec:finite}. For fourth powers the unconditional result of \cite{Dav2026} takes a different form. In a totally real field, one has $G_K(4)=16$ precisely when some dyadic completion is isomorphic to $\mathbb{Q}_2$.

\section{A dyadic obstruction for every power of two}\label{nf:sec:dyadic}
The first coordinate of a power will count its unit roots modulo
$4k$. Two further coordinates force the occurrence of nonunits
in the same representation.

\begin{lemma}[The scalar coordinate]\label{nf:l:scalar}
Let $k=2^a\geqslant8$, let $e$ be odd with $2e<k$, and let
$A=\mathbb{Z}_2[\pi]$, where $\pi^e=2$. Write $c_i(x)$ for the
coefficient of $\pi^i$ in the basis $1,\ldots,\pi^{e-1}$.
For every $x\in A$, one has
\[
 c_0(x^k)\equiv
 \begin{cases}1,&\text{when $x\in A^\times$,}\\0,&\text{when $x\in\pi A$}\end{cases}
 \pmod {4k}.
\]
\end{lemma}
\begin{proof}
Write $x=B(\pi)$ with $B\in\mathbb{Z}_2[T]$ of degree less than $e$. If
$C_j=[T^j]B(T)^k$, then $c_0(x^k)=\sum_{t\geqslant0}2^t C_{te}$.
Formal differentiation gives
\[
             te\, C_{te}=k[T^{te-1}]B'B^{k-1}.
\]
For $t\geqslant3$, the valuation of $2^t C_{te}$ is at least
$a+t-v_2(t)\geqslant a+2$. The two remaining terms of positive index
have sum
\[
 \frac{2k}{e}
 \left([T^{e-1}]B'B^{k-1}+[T^{2e-1}]B'B^{k-1}\right).
\]
The expression in parentheses is even. If $\overline B(0)=0$, both
coefficients vanish modulo two by their degrees. Otherwise, one has
$\overline B^{\,k}\equiv1$ modulo $T^k$ by Frobenius, and both
coefficients can be taken in $\overline B'/\overline B$.
Factor $\overline B=\prod_i(1-\alpha_i T)$ over
$\overline{\mathbb{F}}_2$, allowing repeated factors. The coefficient at
$2e-1$ is the square of the one at $e-1$, since these are the
power sums of the $\alpha_i$ of orders $2e$ and $e$. Both belong
to $\mathbb{F}_2$. We are left with $B(0)^k$ modulo $4k$. Repeated squaring
gives $1$ modulo $4k$ for odd $B(0)$, while even $B(0)$ gives zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nf:th:obstruction}]
First take $k\geqslant32$, and put $m=k/8$ and $Y=\pi^m$.
Then $e=4m-1$ and $Y^4=2\pi$. Write $x=\sum x_i\pi^i$, and let $b_i\in\{0,1\}$ be the residue of $x_i$ modulo $2$. Frobenius modulo $2A$ and a binomial expansion give
\[
 x^m\equiv B(Y)\pmod{2A}\quad\text{and}\quad x^k\equiv B(Y)^8\pmod{16A},
\]
where $B(T)=b_0+b_1T+b_2T^2+b_3T^3$. Here eighth powers of elements that are congruent modulo $2A$ agree modulo $16A$. In the identity $Y^{4h+j}=2^h\pi^{h+mj}$ with $0\leqslant j<4$, only the terms with $h<4$ matter. Since $m\geqslant4$, the only contributions to $c_1$ and $c_2$ are
$2[T^4]B^8$ and $4[T^8]B^8$, respectively. Indeed, one has
$h+mj\leqslant e$, and at equality a carry reaches only the scalar
coordinate. Modulo $16$, and independently of $b_3$, expanding these two coefficients gives the table
\[
\begin{array}{c|cc|cc}
  &b_1&b_2& c_1(x^k)&c_2(x^k)\\ \hline
 b_0=1&0&0&0&0\\
       &0&1&8&8\\
       &1&0&12&4\\
       &1&1&4&12\\ \hline
 b_0=0&0&\text{either}&0&0\\
       &1&\text{either}&0&4
\end{array}
\]
Thus $c_1+c_2$ kills every unit power and takes the value $4$
precisely on roots of valuation one among the nonunits. Consider
\begin{equation}\label{nf:eq:witness}
        \nu=(4k-1)+(1+\pi)^k+3\pi^k .
\end{equation}
Its scalar coordinate is $0$ modulo $4k$. Its first coordinate is
$12$ modulo $16$, which forces a unit root. Lemma~\ref{nf:l:scalar} then
requires at least $4k$ unit roots. Its value of $c_1+c_2$ is
$12$ modulo $16$, forcing at least three roots of valuation one.
The two requirements add. Formula \eqref{nf:eq:witness} itself attains
this count, with $4k-1$ copies of $1^k$. The targets $\nu+4kt$, in which $t$ is a non-negative integer, have the same obstruction and
arbitrarily large norms.

For $k=8$ and $e=3$, reduction modulo $\pi^{13}$ gives the unit steps
$(1,4j,0)$ with $j$ taken modulo $4$, in coordinates modulo $(32,16,16)$.
The nonunit steps are $0$ and $(0,0,4)$. A target with coordinates
$(0,4,12)$ therefore requires $32$ unit and three nonunit roots.
For $k=16$ and $e=7$, the exact finite computation in
\S\ref{nf:sec:finite} gives the stronger lower bound $69$.
Each finite witness is a sum of power residues, hence has a global
eligible lift by choosing integral representatives of the roots and
adding sufficiently large multiples of the modulus. Finally, the polynomial $T^e-2$
is Eisenstein over $\mathbb{Q}_2$, so this is the unique dyadic completion
of $K_k$, with the integer basis used above.
\end{proof}

The distinction between the limiting constant and a pointwise
bound is already visible at small degrees. At $k=16$ we obtain
\[
       69\ \leqslant\ \sup_K G_K(16)\ \leqslant\ 85 .
\]
The local obstruction proves the lower bound. The unconditional
upper bound comes from the Waring--Siegel estimates \cite{Dav2026}.
Our family also gives an infinite sequence of counterexamples to
the coprime case of Anthony et al.'s Conjecture~3.3 \cite{Ant2026},
for which $w_k(\mathbb{Z}_2)=4k$. The cubic octic example was already
recorded in \cite[\S8.4]{Dav2026}.
The estimate $\sup_K G_K(k)=(4+o(1))k$ along powers of two under
weak Bombieri--Lang permits these additive excesses.

\subsection{Eleven extra summands from a fixed modulus}\label{nf:sec:eleven}
\begin{proposition}\label{nf:pr:eleven}
For every $k=2^a\geqslant256$ the field $K_k$ in
Theorem~\ref{nf:th:obstruction} satisfies the unconditional bounds
\[
 w_k(\mathbb{Z}_2[2^{1/(k/2-1)}])\geqslant4k+11\quad\text{and}\quad G_{K_k}(k)\geqslant4k+11 .
\]
\end{proposition}
\begin{proof}
Set $M=k/32\geqslant8$ and $e=16M-1$. If $x=\sum x_i\pi^i$, put
$B(T)=\sum_{i=0}^{15} b_iT^i$, where $b_i\in\{0,1\}$ is the residue of $x_i$ modulo $2$.
With $Y=\pi^M$, we have $Y^{16}=2\pi$. Frobenius gives
$x^M\equiv B(Y)$ modulo $2A$, so that $x^k\equiv B(Y)^{32}$ modulo $64A$.
We define additive coordinates on $A/64A$ by putting
\[
 V_{16h+j}(z)=c_{h+Mj}(z)\pmod {64}
 \qquad(0\leqslant h<6\ \text{and}\ 0\leqslant j<16).
\]
The indices $h+Mj$ are distinct and strictly below $e$.
Since $Y^{16h+j}=2^h\pi^{h+Mj}$, at $z=x^k$ the coordinates are
\[
             V_i(x^k)=2^{\lfloor i/16\rfloor}[T^i]B(T)^{32}\pmod{64}.
\]
On these digits we use three linear forms with values in $\mathbb{Z}/64\mathbb{Z}$, namely
\[
\begin{aligned}
 \ell_1&=9V_8+V_{16}-2V_{32},\\
 \ell_2&=10V_8-V_{10}+V_{14}-V_{28}-2V_{32}+V_{40},\\
 \ell_3&=7V_8-V_{32}+V_{64}.
\end{aligned}
\]
Every unit power has image $0$ under $\ell=(\ell_1,\ell_2,\ell_3)$. The
images of the nonunit powers form the six-element set
\[
 \{0,(0,0,16)\}\ \cup\
 \{(56,8+16j,44-16j):0\leqslant j<4\}\pmod {64}.
\]
This is a single finite polynomial identity, independent of $k$.
To verify it, take the $2^{16}$ binary coefficient lists
$(b_0,\ldots,b_{15})$. Square each polynomial five times in
$(\mathbb{Z}/64\mathbb{Z})[T]/(T^{65})$, read the indicated coefficients and group
by $b_0$. This exhaustive calculation gives both image
sets above. The same calculation shows that the $k$-th powers of $\pi$ and of $\pi^2$ have the images $(56,56,60)$ and $(0,0,16)$, respectively, and that the $k$-th power of $\pi+\pi^2$ has the image $(56,40,12)$.

Use the target
\[
 \nu_*=(4k-1)+(1+\pi)^k+7\pi^k+3\pi^{2k}+(\pi+\pi^2)^k .
\]
Its image is $(0,48,32)$. Let $r$ count summands whose image
starts with $56$, and let $t$ count those with image $(0,0,16)$.
The first coordinate gives $8\mid r$, and the second gives
$r>0$. If $r=8$, adding the second and third coordinates gives
\[
                     52r+16t\equiv48+32\pmod{64},
\]
so that $t\equiv3$ modulo $4$. If $r\geqslant16$, the required count is already
exceeded. Thus at least eleven nonunit roots are necessary.
The $c_1$ coordinate modulo $8$ still forces a unit, and the
scalar coordinate forces $4k$ of them. These congruences persist
for the targets $\nu_*+4kt'$ with $t'\geqslant0$. The displayed representation of
$\nu_*$ attains the lower bound on that particular target.
\end{proof}

\section{Exact local certificates and their global consequences}
\label{nf:sec:finite}
For the following checks let $k=2^a$ and $K=\mathbb{Q}(2^{1/e})$.
Put $c=(a+1)e+1$. In $A=\mathbb{Z}_2[\pi]$ with $\pi^e=2$, the logarithm
and exponential identify $1+\pi^{e+1}A$ with $\pi^{e+1}A$,
giving $(1+\pi^{e+1}A)^k=1+\pi^c A$.
Every primitive residue representation modulo $\pi^c$ lifts to
the full congruence class by varying a unit root. Powers modulo
$\pi^c$ depend only on roots modulo $\pi^{e+1}$. For example,
the $j$-th binomial term in the change of a root has valuation at
least $e(a-v_2(j))+j(e+1)\geqslant c$ for $1\leqslant j\leqslant k$.
Thus we enumerate the $2^{e+1}$ roots with scalar digit
in $\{0,1,2,3\}$ and with the other digits in $\{0,1\}$. In the target the coordinate
moduli are $2^{a+2}$ for the scalar and $2^{a+1}$ for every
other coordinate.

Write $\mathcal{P}$ for the set of power residues and $U\subset\mathcal{P}$ for the set of those
of units, and put $H=\langle\mathcal{P}\rangle$. Starting with $\{0\}$ at
length zero gives ordinary distances in the additive group $H$.
Starting with $U$ at length one gives primitive distances. In
each case one step adds an element of $\mathcal{P}$. The first distances
are lower bounds for the ordinary local width. The maximum
primitive distance gives the primitive local width by lifting.
When the two maxima agree, the local value is exact for both widths. Table~\ref{nf:tab:bfs} records the results.

\begin{table}[htbp]\centering
\caption{Independent finite computations. The last column is the
global conclusion under weak Bombieri--Lang. The octic value $35$
was already known unconditionally.}\label{nf:tab:bfs}
\begin{tabular}{@{}rr r r rr l@{}}\toprule
$k$&$e$&$\#\mathcal{P}$&$|H|$&ordinary mod $\pi^c$&primitive&
$G_{\mathbb{Q}(2^{1/e})}(k)$\\\midrule
8&1&2&32&31&32&$=32$\\
8&2&4&64&17&17&$=17$\\
8&3&6&512&35&35&$=35$\\
8&4&11&256&8&8&$\leqslant17$\\
8&5&20&8192&21&21&$=21$\\
16&5&18&4096&67&67&$=67$\\
16&7&68&131072&69&69&$=69$\\
32&7&66&32768&131&131&$=131$\\
\bottomrule\end{tabular}
\end{table}

For $k=8$ and $e=1$ the deeper congruence $32$ modulo $64$ supplies the
ordinary lower bound $32$. At the odd places the primitive width
is at most $k+1$. To see this, let $H_0$ be the nonzero residue
$k$-th powers and $E$ the subfield they generate. The additive
stabilizer of a repeated sumset of $H_0\cup\{0\}$ is stable under
$H_0$, and is therefore zero or all of $E$. By Kneser's
inequality $k$ terms cover $E$, since $k|H_0|\geqslant |E|-1$.
Reserve $1^k$ and lift by the unit derivative. This proves the
last column using \eqref{nf:eq:main}. In particular the entries 17, 21, 67, 69 and 131 use matching ordinary local lower
bounds.

Here are direct witnesses in the coordinate order of the table.
For $(k,e)=(8,2)$ take $8\pi$, and for $(k,e)=(8,5)$ take $8\pi^4$, in the indicated
quotients. For $(k,e)=(16,5)$ take $8\pi^2+4\pi^3+20\pi^4$, for $(k,e)=(16,7)$ take $16\pi^4+16\pi^6$, and for $(k,e)=(32,7)$ take $48\pi^4+16\pi^5+16\pi^6$.
The following recurrence reproduces the table and these witnesses. For a root write $b(T)=\sum_{j<e}b_jT^j$, and put $C_j=[T^j]b(T)^k$. The step in coordinate $i$ is $\sum_{t\geqslant0}2^t C_{i+te}$, reduced modulo the coordinate modulus above. List each distinct step once. From each newly reached residue, add every step coordinatewise and assign each previously unseen result the next distance. Stop when there are no new residues. Starting from $0$ at distance zero gives the ordinary column and the distance of each witness. Starting from $U$ at distance one gives the primitive column. The earlier local computations
for eighth powers in \cite[\S\S5.3,8.4]{Dav2026} provide independent
comparisons. Ramified local Waring numbers in this family are also
studied in \cite{Ant2026}.

\section{Two remaining questions}\label{sec:questions}
The dyadic examples leave open the size of the excess over $4k$ when the number field varies. Writing
$U(k)=\sup_K\Gamma_{0,K}(k)$, the current comparison along
powers of two is
\[
          U(2^a)-4\cdot2^a\geqslant11 \quad(a\geqslant8)\qquad\text{and}\qquad
          U(2^a)-4\cdot2^a=o(2^a)\quad(a\to\infty).
\]
The first bound is Proposition~\ref{nf:pr:eleven}, and the second is \cite[Theorem~5.36]{Dav2026}. Determining whether the excess is bounded is a stronger question
than the pointwise $4k$ assertion settled here. The three forms
in \S\ref{nf:sec:eleven} provide a starting point at precision
$64$. A separate analytic question is what happens at $s=2k$
for fields whose local width is already below that index. The
minor-arc argument for all targets uses the positive exponent
$s-2k$. At equality a saving on the critical minor-arc moment
itself would suffice, together with an appropriate major-arc
analysis. For almost all targets the endpoint is
$s=k$.

\subsection*{Acknowledgements}
The first author thanks his doctoral advisor, the second author, and R.~C.~Vaughan, then a visiting member of the faculty, for the inspiring courses in analytic number theory that he took with each of them, and for their support and encouragement. He is also grateful to Enrico Bombieri for the guidance that he received as a visiting postdoctoral fellow at the Institute for Advanced Study. Both authors thank the engineers and mathematicians at OpenAI, Google and Anthropic, in particular Levent Alp\"oge, for their contributions to mathematics through advances in machine learning.

\subsection*{Statement on the use of artificial intelligence}
The first author used OpenAI's Astra~6.2 for mathematical exploration, checking references and preparing the exposition. The second author used Claude (Anthropic) to prepare this revision and to reproduce the finite computations in \S\S\ref{nf:sec:dyadic} and \ref{nf:sec:finite}. A Lean formalization of the deduction from weak Bombieri--Lang to Hypothesis $K^*$ and its consequences for Waring's problem is underway.

\bibliographystyle{amsbracket}

\begin{thebibliography}{15}

\bibitem{Abr1997a}
D. Abramovich, \emph{Lang maps and Harris's conjecture}, Israel J. Math. \textbf{101} (1997), 85--91.

\bibitem{Alp2026}
L. Alp\"oge, announcement on X of 7 December 2026, and the accompanying archive of Lean statements, which contains the file \mbox{\path{BombieriLangConjecture.lean}}; see\newline
\url{https://x.com/__alpoge__/status/2130080183470411888}\newline
and \url{https://alpo.ge/statements_only.tar.gz} (accessed December 2026).

\bibitem{Desc2026}
\emph{Alp\"oge's 41 Lean files described}, draft~0.5, 7 December 2026, a description in ordinary mathematical notation of the statements in Alp\"oge's archive, written and audited by the AI systems Claude, Codex and Gemini, and hosted on the web pages of M.~O.~Rubinstein; accessed on 10 December 2026 at\newline
\url{https://www.math.uwaterloo.ca/~mrubinst/alpoge_41_statements/}.

\bibitem{Ant2026}
L. Anthony, J. Burton, I. Deegbe, S. England, S. Hamblen, R. Knowles, L. Stewart and H. Wright, \emph{Waring
numbers of ramified $p$-adic rings}, Funct. Approx. Comment. Math. \textbf{74} (2026), 39--61.

\bibitem{Bir1961}
B. J. Birch, \emph{Waring's problem in algebraic number fields}, Proc. Cambridge Philos. Soc. \textbf{57} (1961),
449--459.

\bibitem{Bro2009}
T. D. Browning, \emph{Quantitative arithmetic of projective varieties}, Progr. Math. \textbf{277}, Birkh\"auser,
Basel, 2009.

\bibitem{Dav1999}
M. Davidson, \emph{On Waring's problem in number fields}, J. London Math. Soc. (2) \textbf{59} (1999), 435--447.

\bibitem{Dav2026}
M. Davidson, \emph{Efficient differencing and linear bounds in the Waring--Siegel problem}, version~4, 7 December
2026, arXiv:2611.38310v4.

\bibitem{DW2026BL}
M. Davidson and T. D. Wooley, \emph{Bombieri--Lang, Hypothesis $K^*$, and Waring's problem}, preprint, December
2026.

\bibitem{DW2026}
M. Davidson and T. D. Wooley, \emph{Efficient differencing and linear bounds in the Waring--Siegel problem},
version~5, manuscript dated 9 December 2026, to appear as arXiv:2611.38310v5.

\bibitem{Hoo1997}
C. Hooley, \emph{On Hypothesis $K^*$ in Waring's problem}, in: Sieve methods, exponential sums, and their
applications in number theory, London Math. Soc. Lecture Note Ser. \textbf{237}, Cambridge University Press,
Cambridge, 1997, pp. 175--186.

\bibitem{Hua1951}
L.-K. Hua, \emph{On exponential sums over an algebraic number field}, Canad. J. Math. \textbf{3} (1951), 44--51.

\bibitem{Lan1986}
S. Lang, \emph{Hyperbolic and Diophantine analysis}, Bull. Amer. Math. Soc. (N.S.) \textbf{14} (1986), 159--205.

\bibitem{Vau1997}
R. C. Vaughan, \emph{The Hardy--Littlewood method}, 2nd ed., Cambridge Tracts in Math. \textbf{125}, Cambridge
University Press, Cambridge, 1997.

\bibitem{VW2002}
R. C. Vaughan and T. D. Wooley, \emph{Waring's problem: a survey}, in: Number theory for the millennium, III,
A K Peters, Natick, MA, 2002, pp. 301--340.

\bibitem{Voj1987}
P. Vojta, \emph{Diophantine approximations and value distribution theory}, Lecture Notes in Math. \textbf{1239},
Springer, Berlin, 1987.

\end{thebibliography}

\end{document}